\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[a4paper,left=27mm,right=27mm,top=25mm,bottom=27mm]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={A midpoint locally uniformly rotund Banach space with the Daugavet property},
  pdfsubject={Midpoint local uniform rotundity and the Daugavet property},
  pdfkeywords={Daugavet property, MLUR, Schur property, smooth norm}
}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\DPr}{\mathrm{DPr}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\abs}[1]{\left\lvert #1\right\rvert}
\newcommand{\Jcal}{\mathcal J}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,d\mu}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=*,itemsep=3pt,topsep=5pt}
\allowdisplaybreaks[2]
\title[An MLUR Banach space with the Daugavet property]{A midpoint locally uniformly rotund Banach space\\with the Daugavet property}
\author{Samir Hamad}
\address{Mathematisches Seminar, Christian-Albrechts-Universit\"at zu Kiel, Kiel, Germany}
\email{hamad@math.uni-kiel.de}
\date{November 13, 2026}

\begin{document}

\begin{abstract}
We construct a separable Banach space with the
Daugavet and Schur properties whose norm is midpoint locally uniformly
rotund and G\^ateaux smooth. The
construction combines the ergodic orbit norm of  Dantas, Kaasik and Perreau with a
Bourgain--Rosenthal enlargement in the form developed by Kadets and
Werner. 
\end{abstract}

\maketitle

\section{Introduction}

 Recall that a normed space $X$ has the \emph{Daugavet property} if
\[
  \|\Id+T\|=1+\|T\|
\]
for every rank-one operator $T\colon X\to X$. We write $X\in\DPr$.
The spaces $C[0,1]$ and $L_1[0,1]$, with their usual norms, are standard
examples; see \cite{KSSW00}.

Dantas, Kaasik and
Perreau \cite{DKP26} constructed an equivalent norm on $L_1[0,1]$ that
is weakly midpoint locally uniformly rotund and G\^ateaux smooth and
has the Daugavet property. They also proved in
\cite[Remark~3.16]{DKP26} that this norm is not midpoint locally
uniformly rotund.

\begin{definition}
A norm on a Banach space $X$ is \emph{midpoint locally uniformly rotund}
(\emph{MLUR}) if, for every $x\in S_X$ and every sequence $(h_n)\subset X$,
\[
 \|x+h_n\|\longrightarrow1\quad\text{and}\quad
 \|x-h_n\|\longrightarrow1
 \quad\Longrightarrow\quad
 \|h_n\|\longrightarrow0.
\]
The space $X$ has the \emph{Schur property} if every weakly convergent
sequence in $X$ converges in norm. A norm is \emph{G\^ateaux smooth}
if it is G\^ateaux differentiable at every nonzero point.
\end{definition}

In \cite[Remark~3.16]{DKP26}, the authors noted that
the existence of an MLUR Banach space with the Daugavet
property was unknown. We prove the following theorem.

\begin{theorem}\label{thm:main}
There exist a closed subspace
$E\subset L_1(\mathbb T^{\mathbb N})$ and an equivalent norm $N$ on $E$
such that $(E,N)$ has the Daugavet and Schur properties, and $N$ is
midpoint locally uniformly rotund and G\^ateaux smooth.
\end{theorem}

The proof combines two constructions. The first is the orbit norm of
Dantas, Kaasik and Perreau \cite{DKP26}, defined using an ergodic
measure-preserving transformation and a weighted $\ell_2$-sum along
its orbits. The second is the finite-dimensional enlargement method of
Bourgain and Rosenthal \cite{BR80}, in the form used by Kadets and
Werner \cite{KW04} to construct a space with the Daugavet and Schur
properties. We choose the transformation to be a product rotation whose
coordinate speeds tend to zero. We will use the following standard geometric characterization of the
Daugavet property; see \cite[Lemmas~1.1 and~1.2]{KW04}.

\begin{proposition}\label{thm:characterisation}
A Banach space $X$ has the Daugavet property if and only if,
for every $x\in S_X$ and every $\varepsilon>0$,
\[
 B_X=\overline{\conv}\,
 \{y\in S_X:\|x+y\|>2-\varepsilon\}.
\]
\end{proposition}

\section{An orbit norm and finite-dimensional enlargements}\label{sec:orbit}

Let \(\T=\R/\Z\), let
\[
 \Omega=\T^{\N},
\]
and let \(\mu\) be product Haar probability measure. A function in \(L_1(\Omega)\) is said to \emph{depend on finitely many
coordinates} if it has a representative measurable with respect to
the \(\sigma\)-algebra generated by finitely many coordinate maps.
A subspace \(G\subset L_1(\Omega)\) is said to \emph{depend on finitely
many coordinates} if there is a finite set \(I\subset\mathbb N\)
such that every \(g\in G\) has a representative measurable with
respect to \(\sigma(\omega\mapsto\omega_r:r\in I)\).

Enumerate the primes as \((p_r)_{r\ge1}\), and put
\begin{equation}\label{eq:rotation}
 \alpha_r=\frac{2^{-r}}{\sqrt{p_r}},
 \qquad
 T(\omega)_r=\omega_r+\alpha_r\pmod1.
\end{equation}

We state the following lemma without proof.

\begin{lemma}\label{lem:ergodic}
The transformation \(T\) is invertible, measure preserving and ergodic.
Moreover, \(\alpha_r\to0\).
\end{lemma}

Fix
\begin{equation}\label{eq:weights}
 a_k=\frac35\,4^{-\abs{k}}\quad(k\in\Z),
 \qquad
 C=\sum_{k\in\Z}\sqrt{a_k}=3\sqrt{\frac35}.
\end{equation}
In particular, \(a_k>0\), \(\sum_k a_k=1\), and \(C<\infty\).
For \(f\in L_1(\Omega)\), define
\begin{equation}\label{eq:norm}
 \Jcal f(\omega)=\bigl(\sqrt{a_k}f(T^k\omega)\bigr)_{k\in\Z},
 \qquad
 N(f)=\int_\Omega\norm{\Jcal f(\omega)}_2\dd.
\end{equation}
This is the orbit norm introduced in
\cite[Section~3.1]{DKP26}. In particular,
\[
 \norm{f}_1\le N(f)\le C\norm{f}_1
 \qquad(f\in L_1(\Omega)).
\]
Since \(T\) is ergodic, \cite[Theorem~3.4]{DKP26}
shows that \(N\) is strictly convex and G\^ateaux smooth
away from zero. For a subspace \(G\subset L_1(\Omega)\), write
\[
 B_1(G)=\{g\in G:\norm{g}_1\le1\},
 \qquad
 S_N(G)=\{g\in G:N(g)=1\}.
\]
We also write \(B_N(G)=\{g\in G:N(g)\le1\}\).
We use the following metric for convergence in measure:
\begin{equation}\label{eq:measuremetric}
 d(f,g)=\inf\{\varepsilon>0:
          \mu(\abs{f-g}\ge\varepsilon)\le\varepsilon\}.
\end{equation}
Notice that
\begin{equation}\label{eq:metricbounds}
 d(f,g)\le\sqrt{\norm{f-g}_1},
 \qquad
 d(tf,tg)\le\max\{1,\abs{t}\}\,d(f,g).
\end{equation}

The following lemma is a reformulation of
\cite[Lemma~2.4 and its proof]{KW04}.
The statement there is formulated in terms of functions \(v_{ij}\);
its proof constructs them as products \(v_{ij}=u_iq_{ij}\).
We state explicitly the properties of the factors \(q_{ij}\)
needed below.

Here a nonnegative multiplier means simply a measurable function
\(q:\Omega\to[0,\infty)\) belonging to \(L_1(\Omega)\), used through
pointwise multiplication:
\[
(gq)(\omega)=g(\omega)q(\omega).
\]
Let \(I\subset\mathbb N\) be a finite set of
coordinates supporting \(G \subset L_1(\Omega)\).
Saying that each block \((q_{ij})_{j=1}^s\) depends on one fresh
coordinate means that there are distinct indices
\(r_1,\ldots,r_m\in\mathbb N\setminus I\) and nonnegative functions
\(Q_{ij}\in L_1(\mathbb T)\) such that
\[
  q_{ij}(\omega)=Q_{ij}(\omega_{r_i})
  \qquad\text{for almost every }\omega\in\Omega.
\]
Consequently, each block is independent of the coordinates
supporting \(G\).
\begin{lemma}\label{lem:KW}
Let \(I\subset\N\) be finite, let \(G\) be a finite-dimensional subspace
of \(L_1(\Omega)\) depending only on the coordinates in \(I\), let
\(u_1,\ldots,u_m\) belong to its \(L_1\)-unit sphere, and let
\(0<\beta<1\). There are an integer \(s\ge1\) and nonnegative functions
\(Q_{ij}\in L_1(\T)\), \(1\le i\le m\), \(1\le j\le s\), such that,
for every choice of pairwise distinct indices
\(r_1,\ldots,r_m\in\N\setminus I\), the multipliers
\[
 q_{ij}(\omega)=Q_{ij}(\omega_{r_i})
\]
satisfy
\begin{equation}\label{eq:KWdistribution}
 \E q_{ij}=1,\qquad
 \E\min(q_{ij},1)\le\frac{\beta}{2},\qquad
 \E\left|\frac1s\sum_jq_{ij}-1\right|\le\beta,
\end{equation}
and, for
\[
 F=G+\spn\{u_iq_{ij}:1\le i\le m,\ 1\le j\le s\},
\]
one has
\begin{equation}\label{eq:KWball}
 \sup_{f\in B_1(F)}\dist_d(f,B_1(G))\le\beta.
\end{equation}
The blocks \((q_{ij})_{j=1}^s\), \(1\le i\le m\), are mutually
independent and independent of the coordinates in \(I\).
\end{lemma}
\begin{proof}
 We use the construction in the proof of
\cite[Lemma~2.4]{KW04} with error tolerance \(\beta\).
Choose its auxiliary parameter \(\delta>0\) sufficiently small,
also requiring \(\delta\le\beta\), and let \(h\in L_1[0,1]\)
satisfy all conclusions of \cite[Lemma~2.2]{KW04}
for this parameter. In particular,
\[
 h\ge0,\qquad
 \int_0^1 h(t)\,dt=1,\qquad
 \int_0^1|h(t)-1|\,dt\ge2-\delta.
\]

Let \(\lambda\) denote normalized Haar measure on \(\mathbb T\).
Since \((\mathbb T,\lambda)\) is an atomless standard probability
space, it supports a sequence of independent random variables
\(Q_j:\mathbb T\to[0,\infty)\), each having the same distribution
as \(h\).
By \cite[Lemma~2.2(c)]{KW04}, there is an integer \(s\ge1\) such that
\[
 \int_{\mathbb T}
 \left|\frac1s\sum_{j=1}^s Q_j(t)-1\right|\,d\lambda(t)
 \le\delta.
\]
Set \(Q_{ij}=Q_j\) for all \(i,j\), and fix any pairwise distinct
indices \(r_1,\ldots,r_m\in\N\setminus I\). Define
\[
 q_{ij}(\omega):=Q_{ij}(\omega_{r_i}).
\]
These are nonnegative integrable functions. For each \(i\),
the entire block \((q_{ij})_{j=1}^s\) depends only on
coordinate \(r_i\). The product structure of \(\mu\) makes
these blocks mutually independent and independent of the
coordinates in \(I\).

We now verify the asserted properties.
Since \(q_{ij}\) has the same distribution as \(h\),
\[
 \E q_{ij}=1,
 \qquad
 \E|q_{ij}-1|\ge2-\delta.
\]
For every \(x\ge0\), one has
\[
 |x-1|=x+1-2\min(x,1).
\]
Consequently,
\[
 \E\min(q_{ij},1)
 =\frac{\E q_{ij}+1-\E|q_{ij}-1|}{2}
 \le\frac{\delta}{2}
 \le\frac{\beta}{2}.
\]
Moreover, the definition of the block gives
\[
 \E\left|\frac1s\sum_{j=1}^s q_{ij}-1\right|
 =
 \int_{\mathbb T}
 \left|\frac1s\sum_{j=1}^s Q_j(t)-1\right|\,d\lambda(t)
 \le\delta\le\beta.
\]
This proves \eqref{eq:KWdistribution}.

For every \(g\in G\), independence and nonnegativity yield
\[
 \|gq_{ij}\|_1
 =\E(|g|q_{ij})
 =(\E|g|)(\E q_{ij})
 =\|g\|_1.
\]
In particular, the products \(v_{ij}:=u_iq_{ij}\) belong to
\(L_1(\Omega)\), and \(\|v_{ij}\|_1=1\).
Thus
\[
 F=G+\operatorname{span}
 \{v_{ij}:1\le i\le m,\ 1\le j\le s\}
\]
is a well-defined finite-dimensional subspace, depending only
on the coordinates in \(I\cup\{r_1,\ldots,r_m\}\).

The above construction is the one used in the proof of
\cite[Lemma~2.4]{KW04}, carried out on the fresh coordinates
\(r_1,\ldots,r_m\). Their particular indices do not affect the
argument. Thus part~(c) of that lemma gives
\[
 \sup_{f\in B_1(F)}
 \operatorname{dist}_d(f,B_1(G))\le\beta,
\]
which is \eqref{eq:KWball}.
\end{proof}

The next estimate is the additional ingredient.

\begin{lemma}\label{lem:multiplier}
Let \(y\in L_1(\Omega)\) depend on a finite coordinate set \(I\), and let
\(q\in L_1(\T)\) be nonnegative with \(\int_\T q=1\).
For \(r\notin I\), put \(q_r(\omega)=q(\omega_r)\) and
\[
 D_r(q)=\sum_{k\in\Z}\sqrt{a_k}\,
        \norm{q(\,\cdot+k\alpha_r)-q}_{L_1(\T)}.
\]
Then \(D_r(q)\to0\) as \(r\to\infty\), and
\begin{equation}\label{eq:commutator}
 \norm{\Jcal (yq_r)-q_r\Jcal y}_{L_1(\Omega;\ell_2)}
 \le\norm{y}_1D_r(q).
\end{equation}
Consequently,
\begin{equation}\label{eq:multipliernorm}
 \abs{N(yq_r)-N(y)}\le\norm{y}_1D_r(q).
\end{equation}
\end{lemma}

\begin{proof}
For each fixed integer \(k\), translation continuity in \(L_1(\T)\) and
\(\alpha_r\to0\) give
\[
 \norm{q(\,\cdot+k\alpha_r)-q}_1\longrightarrow0.
\]
These quantities are at most \(2\norm{q}_1=2\), so the summability of
\((\sqrt{a_k})_k\) proves \(D_r(q)\to0\).

The \(k\)-th coordinate of the difference in
\eqref{eq:commutator} is
\[
 \sqrt{a_k}\,y(T^k\omega)
 \bigl(q(\omega_r+k\alpha_r)-q(\omega_r)\bigr).
\]
Using \(\norm{\cdot}_2\le\norm{\cdot}_1\) and Tonelli's theorem,
we obtain
\begin{align*}
&\norm{\Jcal(yq_r)-q_r\Jcal y}_{L_1(\Omega;\ell_2)}
\\
&=\int_\Omega
  \left(
    \sum_{k\in\Z}a_k\,|y(T^k\omega)|^2
    \bigl|q(\omega_r+k\alpha_r)-q(\omega_r)\bigr|^2
  \right)^{1/2}
  \,d\mu(\omega)
\\
&\le\int_\Omega
  \sum_{k\in\Z}\sqrt{a_k}\,|y(T^k\omega)|
  \bigl|q(\omega_r+k\alpha_r)-q(\omega_r)\bigr|
  \,d\mu(\omega)
\\
&=\sum_{k\in\Z}\sqrt{a_k}
  \int_\Omega |y(T^k\omega)|
  \bigl|q(\omega_r+k\alpha_r)-q(\omega_r)\bigr|
  \,d\mu(\omega).
\end{align*}
Since \(y\circ T^k\) depends only on the coordinates in \(I\)
and \(r\notin I\), the product measure structure gives
\begin{align*}
&\int_\Omega |y(T^k\omega)|
  \bigl|q(\omega_r+k\alpha_r)-q(\omega_r)\bigr|
  \,d\mu(\omega)
\\
&=\left(\int_\Omega |y(T^k\omega)|\,d\mu(\omega)\right)
  \left(\int_\T |q(t+k\alpha_r)-q(t)|\,dt\right)
\\
&=\norm{y}_1\,
  \norm{q(\,\cdot+k\alpha_r)-q}_{L_1(\T)},
\end{align*}
where the last equality uses that \(T\) preserves measure.
Consequently,
\[
 \norm{\Jcal(yq_r)-q_r\Jcal y}_{L_1(\Omega;\ell_2)}
 \le \norm{y}_1
     \sum_{k\in\Z}\sqrt{a_k}\,
     \norm{q(\,\cdot+k\alpha_r)-q}_{L_1(\T)}
 =\norm{y}_1D_r(q),
\]
which proves \eqref{eq:commutator}.

Finally, \(\norm{\Jcal y}_2\) depends only on the coordinates in \(I\).
Independence, \(q_r\ge0\), and \(\E q_r=1\) therefore give
\[
 \norm{q_r\Jcal y}_{L_1(\Omega;\ell_2)}
 =\int_\Omega q_r\norm{\Jcal y}_2\dd
 =(\E q_r)\int_\Omega\norm{\Jcal y}_2\dd
 =N(y).
\]
The reverse triangle inequality now yields
\begin{align*}
 \abs{N(yq_r)-N(y)}
 &=\left|\norm{\Jcal(yq_r)}_{L_1(\Omega;\ell_2)}
          -\norm{q_r\Jcal y}_{L_1(\Omega;\ell_2)}\right|\\
 &\le\norm{\Jcal(yq_r)-q_r\Jcal y}_{L_1(\Omega;\ell_2)}\\
 &\le\norm{y}_1D_r(q),
\end{align*}
which is \eqref{eq:multipliernorm}.
\end{proof}

Here \(C\) is the constant defined in \eqref{eq:weights}.
\begin{proposition}\label{prop:extension}
Let \(G\subset L_1(\Omega)\) be finite dimensional and depend on finitely
many coordinates. Given \(y_1,\ldots,y_m\in S_N(G)\) and
\(0<\beta,\eta<1\), there are a finite-dimensional space \(F\supset G\),
depending on finitely many coordinates, an integer \(s\ge1\), and
\(w_{ij}\in S_N(F)\) such that
\begin{align}
 N(x+w_{ij})&\ge2-2\beta-2\eta
 &&(x\in S_N(G),\ i\le m,\ j\le s),\label{eq:extensionD}\\
 N\left(y_i-\frac1s\sum_{j=1}^s w_{ij}\right)&\le C\beta+\eta
 &&(i\le m),\label{eq:extensionA}\\
 \sup_{f\in B_1(F)}\dist_d(f,B_1(G))&\le\beta.
 \label{eq:extensionM}
\end{align}
\end{proposition}

\begin{proof}

Let \(I\subset\N\) be a finite coordinate set supporting \(G\).
Apply Lemma~\ref{lem:KW} with tolerance \(\beta\) to
\[
 u_i=\frac{y_i}{\norm{y_i}_1},\qquad i=1,\ldots,m.
\]
This gives an integer \(s\) and fixed profiles \(Q_{ij}\).
By Lemma~\ref{lem:multiplier}, \(D_r(Q_{ij})\to0\) for each of these
finitely many profiles. Choose pairwise distinct
\(r_1,\ldots,r_m\in\N\setminus I\) sufficiently large that
\begin{equation}\label{eq:smalltranslation}
 D_{r_i}(Q_{ij})<\eta
 \qquad(1\le i\le m,\ 1\le j\le s).
\end{equation}
Let \(q_{ij}\) be the corresponding multipliers from Lemma~\ref{lem:KW},
and put
\[
 v_{ij}=y_iq_{ij},\qquad
 F=G+\spn\{v_{ij}:1\le i\le m,\ 1\le j\le s\}.
\]
Since each \(y_i\) is a nonzero scalar multiple of \(u_i\), this is
the same space \(F\) as in Lemma~\ref{lem:KW}. Hence
\eqref{eq:extensionM} follows directly from \eqref{eq:KWball}.

Norm equivalence gives \(\norm{y_i}_1\le N(y_i)=1\).
Consequently, \eqref{eq:commutator} and
\eqref{eq:smalltranslation} imply
\[
 \norm{\Jcal v_{ij}-q_{ij}\Jcal y_i}_{L_1(\Omega;\ell_2)}
 \le\norm{y_i}_1D_{r_i}(Q_{ij})\le\eta.
\]
We repeat the argument from Lemma~\ref{lem:multiplier}. Since \(T\) acts coordinatewise, \(\Jcal y_i\) still depends only
on \(I\). Independence and \(\E q_{ij}=1\) therefore give
\[
 \norm{q_{ij}\Jcal y_i}_{L_1(\Omega;\ell_2)}
 =\int_\Omega q_{ij}\norm{\Jcal y_i}_2\dd
 =(\E q_{ij})N(y_i)=1.
\]
The reverse triangle inequality now yields
\begin{equation}\label{eq:almostunit}
 \begin{aligned}
 \abs{N(v_{ij})-1}
 &\le\norm{\Jcal v_{ij}-q_{ij}\Jcal y_i}_{L_1(\Omega;\ell_2)}
 \le\eta.
 \end{aligned}
\end{equation}
As \(N(v_{ij})\ge1-\eta>0\), define
\[
 w_{ij}=\frac{v_{ij}}{N(v_{ij})}\in S_N(F).
\]
The cost of this normalization is exactly
\[
 N(w_{ij}-v_{ij})
 =\left|\frac1{N(v_{ij})}-1\right|N(v_{ij})
 =\abs{1-N(v_{ij})}\le\eta.
\]

 Now fix any \(x\in S_N(G)\) and any pair \((i,j)\), and write
\[
 A=\Jcal x,\qquad B=\Jcal y_i,\qquad q=q_{ij}.
\]
Both \(A\) and \(B\) depend only on \(I\), so the pair \((A,B)\)
is independent of \(q\). At each point, the reverse triangle
inequality in \(\ell_2\) gives
\begin{align*}
 \norm{A+qB}_2
 &\ge\bigl|\norm{A}_2-q\norm{B}_2\bigr|\\
 &=\norm{A}_2+q\norm{B}_2
   -2\min\{\norm{A}_2,q\norm{B}_2\}.
\end{align*}
The last term measures the possible cancellation. To control it,
observe that for \(a,b,t\ge0\),
\[
 \min\{a,tb\}\le(a+b)\min\{1,t\}.
\]
 Hence independence and
\eqref{eq:KWdistribution} imply
\begin{align*}
 \int_\Omega\min\{\norm{A}_2,q\norm{B}_2\}\dd
 &\le\int_\Omega
       (\norm{A}_2+\norm{B}_2)\min\{1,q\}\dd\\
 &=\bigl(N(x)+N(y_i)\bigr)\E\min\{1,q\}\\
 &\le(1+1)\frac\beta2=\beta.
\end{align*}
Also,
\[
 \int_\Omega\norm{A}_2\dd=1,
 \qquad
 \int_\Omega q\norm{B}_2\dd=(\E q)N(y_i)=1.
\]
Integrating the pointwise lower bound therefore gives
\[
 \int_\Omega\norm{\Jcal x+q_{ij}\Jcal y_i}_2\dd
 \ge2-2\beta.
\]
We now account separately for the orbit error and the normalization
error. By linearity of \(\Jcal\) and \eqref{eq:almostunit},
\begin{align*}
 N(x+v_{ij})
 &=\norm{\Jcal x+\Jcal v_{ij}}_{L_1(\Omega;\ell_2)}\\
 &\ge\norm{\Jcal x+q_{ij}\Jcal y_i}_{L_1(\Omega;\ell_2)}
     -\norm{\Jcal v_{ij}-q_{ij}\Jcal y_i}_{L_1(\Omega;\ell_2)}\\
 &\ge2-2\beta-\eta.
\end{align*}
It follows that
\[
 N(x+w_{ij})
 \ge N(x+v_{ij})-N(w_{ij}-v_{ij})
 \ge2-2\beta-2\eta.
\]
The multipliers and coordinates were chosen independently of \(x\).
Thus this bound holds for every \(x\in S_N(G)\), which proves
\eqref{eq:extensionD}.

For each fixed \(i\), write \(\bar q_i=s^{-1}\sum_{j=1}^s q_{ij}\).
Before normalization, the average of the new vectors is simply
\[
 \frac1s\sum_{j=1}^s v_{ij}=y_i\bar q_i.
\]
The scalar function \(\bar q_i\) depends only on \(r_i\), so it is
independent of \(y_i\). By norm equivalence and \eqref{eq:KWdistribution}, we obtain
\begin{align*}
 N\left(y_i-\frac1s\sum_{j=1}^s v_{ij}\right)
 &=N\bigl(y_i(1-\bar q_i)\bigr)\\
 &\le C\int_\Omega|y_i|\,|1-\bar q_i|\dd\\
 &=C\norm{y_i}_1\E|1-\bar q_i|\\
 &\le C\beta.
\end{align*}
Finally, averaging the normalization errors gives
\begin{align*}
 N\left(y_i-\frac1s\sum_{j=1}^s w_{ij}\right)
 &\le N\left(y_i-\frac1s\sum_{j=1}^s v_{ij}\right)
       +\frac1s\sum_{j=1}^sN(v_{ij}-w_{ij})\\
 &\le C\beta+\eta.
\end{align*}
This proves \eqref{eq:extensionA} and completes the proof.
\end{proof}

\section{A midpoint locally uniformly rotund Daugavet space}\label{sec:construction}

We first record how total boundedness in measure interacts with the orbit norm.
The midpoint-defect estimate below is the one used in
\cite[Theorem~3.5]{DKP26}. Total boundedness in measure strengthens
the conclusion to norm convergence, giving MLUR directly.

\begin{lemma}\label{lem:MLUR}
Let \(Y\) be a closed subspace of \(L_1(\Omega)\) whose \(L_1\)-unit ball
is totally bounded for convergence in measure. Then the restriction
\(N|_Y\) is MLUR, and \(Y\) has the Schur property.
\end{lemma}

\begin{proof}
By \eqref{eq:metricbounds}, every \(L_1\)-bounded subset of \(Y\) is totally
bounded for convergence in measure.

Let \(x\in S_N(Y)\), and let \((h_n)\subset Y\) satisfy
\[
 N(x+h_n)\longrightarrow1,\qquad
 N(x-h_n)\longrightarrow1.
\]
The sequence \((h_n)\) is bounded. Put \(U=\Jcal x\), \(V_n=\Jcal h_n\), and
\[
 \Delta_n=
 \frac{\norm{U+V_n}_2+\norm{U-V_n}_2}{2}-\norm{U}_2.
\]
Then \(\Delta_n\ge0\), and
\begin{equation}\label{eq:defect}
 \int_\Omega\Delta_n\dd
 =\frac{N(x+h_n)+N(x-h_n)}2-1\longrightarrow0.
\end{equation}
The triangle inequality also gives
\[
 \norm{V_n}_2\le\norm{U}_2+\Delta_n.
\]
Using the coordinate indexed by zero, we obtain, for every measurable
\(A\subset\Omega\),
\begin{equation}\label{eq:UI}
 \sqrt{a_0}\int_A|h_n|\dd
 \le\int_A\norm{U}_2\dd+\int_\Omega\Delta_n\dd.
\end{equation}
The integral of \(\norm{U}_2\) is absolutely continuous, and the last term
tends to zero. Treating the finitely many initial indices separately,
\eqref{eq:UI} proves that \((h_n)\) is uniformly integrable.

Take any subsequence of \((h_n)\). Total boundedness in measure supplies a
further subsequence converging in measure to a measurable function \(h\);
here we use completeness of the usual space of measurable functions for
convergence in measure. Uniform integrability and Vitali's theorem give
convergence in \(L_1\), and hence in \(N\), to \(h\). Since \(Y\) is closed,
\(h\in Y\). Passing to the limit yields
\[
 N(x+h)=N(x-h)=N(x)=1.
\]
Strict convexity, established in \cite{DKP26}, implies \(h=0\).
Every subsequence therefore has a further subsequence converging to zero
in \(N\), so \(N(h_n)\to0\). This proves MLUR.

For the Schur assertion, let \((f_n)\subset Y\) be weakly null. Its image
in \(L_1(\Omega)\) is weakly null and therefore uniformly integrable by the
Dunford--Pettis criterion.
Every subsequence has a further subsequence converging in measure, and
then in \(L_1\), by uniform integrability. The limit must be zero because
the sequence is weakly null in \(L_1\). It follows that
\(\norm{f_n}_1\to0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We complete the proof along the lines of the Kadets--Werner construction
\cite[Section~2]{KW04}, obtaining the desired space as the closure of an
increasing union of finite-dimensional subspaces. For this, choose
\[
 \beta_n=2^{-n-5}\qquad(n\ge1).
\]
We construct increasing finite-dimensional subspaces
\[
 E_1\subset E_2\subset\cdots\subset L_1(\Omega),
 \qquad E_1=\spn\{\one\},
\]
each depending on finitely many coordinates. Suppose that \(E_n\) has
been chosen. Take a finite \(\beta_n\)-net with respect to \(N\),
\[
 \{y_{n,1},\ldots,y_{n,m_n}\}\subset S_N(E_n),
\]
and apply Proposition~\ref{prop:extension} with
\(\beta=\eta=\beta_n\). This gives \(E_{n+1}\), an integer \(s_n\), and
\(w_{n,i,j}\in S_N(E_{n+1})\) satisfying
\begin{align}
 N(x+w_{n,i,j})&\ge2-4\beta_n
 &&(x\in S_N(E_n)),\label{eq:stageD}\\
 N\left(y_{n,i}-\frac1{s_n}\sum_jw_{n,i,j}\right)
 &\le(C+1)\beta_n,\label{eq:stageA}\\
 \sup_{f\in B_1(E_{n+1})}\dist_d(f,B_1(E_n))
 &\le\beta_n.\label{eq:stageM}
\end{align}
In the last line one may choose an approximant attaining the infimum,
since \(B_1(E_n)\) is compact.

Set
\begin{equation}\label{eq:finalspace}
 E=\overline{\bigcup_{n\ge1}E_n}^{\,\norm{\cdot}_1}
  =\overline{\bigcup_{n\ge1}E_n}^{\,N}.
\end{equation}
 \((E,N)\) is a separable Banach space.

Fix \(x,y\in S_N(E)\) and \(\varepsilon,\delta>0\). Approximate \(x\) and
\(y\) by \(x_0,y_0\in S_N(E_{n_0})\) so that
\[
 N(x-x_0)<\varepsilon/4,\qquad
 N(y-y_0)<\delta/2.
\]
Choose \(n\ge n_0\) sufficiently large that
\[
 4\beta_n<\varepsilon/2,\qquad
 (C+2)\beta_n<\delta/2.
\]
Take a net point \(y_{n,i}\) with \(N(y_0-y_{n,i})\le\beta_n\).
For every \(j\), \eqref{eq:stageD} gives
\[
 N(x+w_{n,i,j})
 \ge N(x_0+w_{n,i,j})-N(x-x_0)>2-\varepsilon,
\]
whereas \eqref{eq:stageA} gives
\[
 N\left(y-\frac1{s_n}\sum_jw_{n,i,j}\right)
 \le N(y-y_0)+(C+2)\beta_n<\delta.
\]
Thus, for every \(x\in S_N(E)\) and \(\varepsilon>0\), the closed convex
hull of
\[
 \{w\in S_N(E):N(x+w)>2-\varepsilon\}
\]
contains \(S_N(E)\), and hence \(B_N(E)\).
Proposition~\ref{thm:characterisation} proves the Daugavet property.

Now put \(\sigma_n=\sum_{j=n}^{\infty}\beta_j\).
Repeated use of \eqref{eq:stageM} shows that, whenever \(m>n\) and
\(f\in B_1(E_m)\), there exists \(g\in B_1(E_n)\) such that
\[
 d(f,g)\le\sum_{j=n}^{m-1}\beta_j\le\sigma_n.
\]
The union \(\bigcup_m B_1(E_m)\) is \(L_1\)-dense in \(B_1(E)\). Using \eqref{eq:metricbounds}, we conclude that
\[
 \sup_{f\in B_1(E)}\dist_d(f,B_1(E_n))\le\sigma_n.
\]
Since \(\sigma_n\to0\) and each finite-dimensional ball \(B_1(E_n)\)
is compact in measure, \(B_1(E)\) is totally bounded in measure. Lemma~\ref{lem:MLUR} now shows that \(N|_E\) is MLUR
and that \(E\) has the Schur property.
Finally, the G\^ateaux differentiability of \(N|_E\)
follows by restriction from that of \(N\) on \(L_1(\Omega)\).

\end{proof}

\section*{Acknowledgement}
The author used OpenAI’s GPT-6 Astra to assist with mathematical exploration, the
development and checking of proofs, and the presentation of arguments. The author takes full responsibility
for the mathematical content and any remaining errors.


\begin{thebibliography}{99}
\raggedright

\bibitem{BR80}
J.~Bourgain and H.~P.~Rosenthal,
\emph{Martingales valued in certain subspaces of $L^1$},
Israel J. Math. \textbf{37} (1980), 54--75.
\href{https://doi.org/10.1007/BF02762868}{doi:10.1007/BF02762868}.

\bibitem{DKP26}
S.~Dantas, J.~K.~Kaasik and Y.~Perreau,
\emph{A strictly convex and smooth Banach space with the Daugavet property},
preprint (2026),
\href{https://arxiv.org/abs/2609.12562}{arXiv:2609.12562}.

\bibitem{KSSW00}
V.~M.~Kadets, R.~V.~Shvidkoy, G.~G.~Sirotkin and D.~Werner,
\emph{Banach spaces with the Daugavet property},
Trans. Amer. Math. Soc. \textbf{352} (2000), 855--873.
\href{https://doi.org/10.1090/S0002-9947-99-02377-6}
{doi:10.1090/S0002-9947-99-02377-6}.

\bibitem{KW04}
V.~Kadets and D.~Werner,
\emph{A Banach space with the Schur and the Daugavet property},
Proc. Amer. Math. Soc. \textbf{132} (2004), 1765--1773.
\href{https://doi.org/10.1090/S0002-9939-03-07278-2}
{doi:10.1090/S0002-9939-03-07278-2}.

\end{thebibliography}
\end{document}